\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\title[Anisotropic polynomial Hessians]{Anisotropic polynomial Hessians: a quadraticity question of de Bondt}
\author{Y. T. Miah}
\date{23 December 2026}
\hypersetup{pdftitle={Anisotropic polynomial Hessians: a quadraticity question of de Bondt},pdfauthor={Y. T. Miah}}
\begin{document}
\begin{abstract}
Can a polynomial of degree greater than two have constant nonzero Hessian
determinant and an anisotropic Hessian at one point? We show that it
cannot, over any characteristic-zero field and in every dimension. This
answers a question of de Bondt, who treated dimensions at most three and
the real case. The key step is a rigidity lemma for possibly singular
Hessians: if the form modulo the radical is anisotropic, then the radical
is spanned by constant vectors. Harder's theorem supplies the hypothesis
of this lemma on the highest-weight terms. Successive changes of weights
then produce a nonsingular initial Hessian, whose determinant forces a
contradiction unless the original polynomial is quadratic.
\end{abstract}
\maketitle
\section{Introduction}

A polynomial with constant nonzero Hessian determinant is an algebraic
solution of the Monge--Amp\`ere equation. The equation admits nonlinear
solutions even in two variables: if $\phi(x,y)=xy+f(x)$, then
\[
 H_\phi=\begin{pmatrix} f''(x)&1\\1&0\end{pmatrix},
 \qquad \det H_\phi=-1 .
\]
Here the vector $(0,1)$ is isotropic at every point, however large the
degree of $f$. Removing this possibility at just one point changes the
conclusion. Over $\mathbb R$, an anisotropic symmetric form is
definite. A nonsingular Hessian has constant signature on the connected
space $\mathbb R^n$; changing the sign of $\phi$ if necessary gives an
entire strictly convex solution. After normalization the real
J\"orgens--Calabi--Pogorelov theorem gives quadraticity
\cite{Pogorelov1972,deBondt2015}. Over a general field, anisotropy is an arithmetic
condition; there need be no compatible ordering.

Let $k$ be a field of characteristic zero. For
$\phi\in k[x_1,\ldots,x_n]$, write
\[
 H_\phi=\left(\frac{\partial^2\phi}{\partial x_i\partial x_j}
              \right)_{1\leq i,j\leq n}.
\]
A symmetric matrix $Q$ over $k$ is \emph{anisotropic} if
$v^{\mathsf T}Qv=0$ for $v\in k^n$ implies $v=0$.

\begin{theorem}\label{thm:main}
Let $k$ be a field of characteristic zero, let $n\geq1$, and let
$\phi\in k[x_1,\ldots,x_n]$. Suppose that
\[
 \det H_\phi\in k^\times
 \quad\text{and}\quad
 H_\phi(a)\text{ is anisotropic over }k
 \text{ for some }a\in k^n.
\]
Then $\deg\phi=2$.
\end{theorem}

De Bondt proved this statement when $n\leq3$, and in every dimension when
$k=\mathbb R$, and asked whether it holds over all characteristic-zero
fields in higher dimension \cite[Theorem~4.2 and Problem~4.4]{deBondt2015}.
His low-dimensional work extends Dillen's treatment of constant
Hessian determinants in the plane \cite{Dillen1991}.
Theorem~\ref{thm:main} answers this question affirmatively.
There is a useful boundary to the higher-dimensional comparison.
Over a number field a nonsingular form in at least five variables
is isotropic if it is isotropic at every real place
\cite[Ch.~VIII, Corollary~3.11]{MilneCFT}. Thus in that range an
anisotropic Hessian is definite at some real embedding, where de
Bondt's real theorem already applies; a nonzero coefficient remains
nonzero under the embedding. The same reduction works when $k$ is
algebraic over $\mathbb Q$: first descend the finitely many
coefficients and the coordinates of $a$ to a number field. Anisotropy
descends to that subfield. In this class of coefficient fields the
dimension not accounted for by those earlier results is four.

There is also a real-closed-field reduction independent of the
number-field argument. For fixed dimension and degree bound, a
counterexample with definite Hessian at a point is described by a
finite system of polynomial equations and inequalities in its
coefficients and that point (use the principal-minor criterion).
Tarski's transfer principle \cite[Theorem~3.1]{KuhlmannTransfer}
would give a real counterexample. Thus definiteness in any real
closure of an ordered coefficient field suffices for the old real
result to apply. This also settles a family of function fields.
Let $k$ be the function field of a smooth complete geometrically
integral curve over a real closed field. If the curve has real points,
specialization away from finitely many points preserves the determinant
condition and any chosen nonzero coefficient of degree at least three.
At every such real specialization the Hessian at the given point
would therefore have to be indefinite. In dimension at least three
this forces the form over $k$ to be isotropic by
\cite[Theorem~9.4]{KnebuschCurves}. If the real locus is empty,
the same hypothesis on signatures is vacuous: every form over $k$
of rank at least three is isotropic; see also
\cite[proof of Proposition~2.2]{Koprowski}. Lower dimensions are
already covered by de Bondt.
Anisotropy over an arbitrary coefficient field alone is a different
condition.

There is also a degree restriction in every dimension. Over the given
field of characteristic zero, translate the anisotropic point to zero and
suppose, apart from affine terms, that the potential has a quadratic
part with Hessian $Q$ and just one further homogeneous part $P$ of
degree $d>2$. For any $x\in k^n$, evaluating the determinant at $tx$
gives $\det(I+t^{d-2}Q^{-1}H_P(x))=1$. Thus $Q^{-1}H_P(x)$ is
nilpotent and selfadjoint for $Q$. Such an operator is zero, the
Witt-index-zero case of \cite[Theorem~1.7(a)]{Pazzis}; a short direct
argument appears in Section~\ref{sec:kernel}. Since $k$ is infinite,
$H_P$ vanishes identically. This already rules out cubic potentials;
for several higher homogeneous parts, the determinant is no longer
that of a single pencil.

The coefficient field matters: anisotropy is tested over
$k$, not over an algebraic closure. For instance, de Bondt exhibits the
anisotropic form $x_1^2+3x_2^2+5x_3^2+10x_4^2$ over $\mathbb Q(i)$
\cite[Example~4.5]{deBondt2015}. At either prime over $5$,
the residue field is $\mathbb F_5$ and $5$ has valuation one.
The binary forms $X^2+3Y^2$ and $Z^2+2W^2$ are both anisotropic
modulo that prime, since $2,3$ are nonsquares. Normalizing the
smallest coordinate valuation to zero, reduction first forces
$X,Y$ into the maximal ideal; dividing the equation by $5$ then
forces $Z,W$ there as well, a contradiction. If this is the
quadratic part of a polynomial over $\mathbb Q(i)$ and its Hessian determinant is a nonzero
constant, the theorem rules out every term of higher degree. No real
embedding or notion of convexity is available in this example.

A recent five-variable example illustrates why the determinant
hypothesis alone is insufficient. In \cite[Theorem~6.1]{MengYang2026}
the authors take $\Psi=A^2+13A+2B$, where $A,B$ are linear
in the three variables $y_1,y_2,y_3$ over $k[x_1,x_2]$.
Whatever the other Hessian entries, the restriction to the $y$-space
is $2(\nabla_y A)(\nabla_y A)^{\mathsf T}$. Thus at every $k$-point
its quadratic form vanishes on a subspace of $y$-directions of
dimension at least two. This example therefore cannot contradict the
one-point anisotropy assumption; the comparison needs only the
displayed form of $\Psi$, not the authors' broader conjecture claims.
The isotropic planes can depend on the point: when $x_2=0$ their
normals in the $y$-space are $(1,3x_1,-x_1^3)$, which have no
nonzero common orthogonal vector as $x_1$ varies. This distinguishes
pointwise isotropy from one affine direction valid everywhere;
compare \cite[Theorem~1.5]{AdamusHajto2026}.

There are nonreal examples of the hypothesis in arbitrarily high
rank, not only the four-dimensional arithmetic one above. Over
$k=\mathbb C(t_1,\ldots,t_m)$ take the diagonal form whose
$2^m$ entries are the squarefree monomials $\prod_{j\in J}t_j$.
Indeed, if $q$ is anisotropic over a field $K$, then over $K((t))$
the value $q(u)$ of any nonzero vector has even $t$-valuation:
after dividing each coordinate by their common lowest power of $t$,
its reduction is nonzero by anisotropy. Hence $q\perp tq$ is
anisotropic over $K((t))$, as the two nonzero contributions have
opposite valuation parity. Iteration proves the assertion over the
iterated Laurent field, hence also its rational function subfield.
Any subform gives a corresponding smaller rank. These examples
test the scope of the hypothesis; they are not additional
nonquadratic solutions. The rank $2^m$ here is the largest possible:
the classical $C_m$ property of an $m$-variable function field over
an algebraically closed field makes every quadratic form in more
than $2^m$ variables isotropic \cite{LangCFields}. For curves over
such constants no new rank is at issue; for surfaces only rank
four lies beyond de Bondt's range.

The proof combines two kinds of rigidity. First, a polynomial Hessian
whose induced form modulo its kernel is anisotropic has a kernel spanned
by constant vectors. Relations among the components of the gradient
supply vector fields along this kernel. Their line flows are classical:
they occur in the work of Gordan and N\"other \cite{GordanNoether1876},
in the derivation approach of de Bondt and van den Essen
\cite[\S2]{deBondtVanEssen2004}, and in the simultaneous conormal
construction of Adamus and Hajto \cite[Appendix~A, Lemma~A.1]{AdamusHajto2026}.
Here the induced endomorphisms on the quotient are both nilpotent and
selfadjoint. Anisotropy forces them to vanish.

Second, Harder's theorem on quadratic forms over a polynomial ring in
one variable transfers the anisotropy assumption to every positive
weighted initial Hessian. We then raise the weights of the variables
absent from the initial form. At each first new tie the Hessian rank
increases. This follows the weighted-leading-form method in
\cite[Theorem~2.2 and \S3]{deBondt2015}; the constant-kernel lemma is what
allows the induction to continue in arbitrary dimension. Once the
initial Hessian has full rank, its determinant weight is incompatible
with a term of ordinary degree greater than two.

Section~\ref{sec:kernel} proves the constant-kernel lemma.
Section~\ref{sec:initial} establishes the anisotropy property for weighted
initial forms. The rank induction and the proof of
Theorem~\ref{thm:main} occupy Section~\ref{sec:proof}.

\section{Anisotropic quotients and constant kernels}\label{sec:kernel}

Put $K=k(x_1,\ldots,x_n)$. If $T$ is a symmetric matrix over $K$, its
radical is $N=\ker T$. The induced nondegenerate form on $K^n/N$ is
anisotropic precisely when
\begin{equation}\label{eq:quotient-anisotropy}
 v^{\mathsf T}Tv=0\quad\Longrightarrow\quad Tv=0
 \qquad(v\in K^n).
\end{equation}
This condition permits $T$ to be singular.

\begin{lemma}\label{lem:kernel}
Let $G\in k[x_1,\ldots,x_n]$, put $T=H_G$, and suppose that
\eqref{eq:quotient-anisotropy} holds. Then there is a subspace
$N_0\subseteq k^n$ such that
\[
 \ker_K T=K\otimes_k N_0.
\]
If $r=\operatorname{rank}_K T$, a linear change of coordinates over $k$
makes $G$ a polynomial in $r$ variables plus an affine polynomial.
If $G$ has no terms of ordinary degree at most one, it is a polynomial
in those $r$ variables alone.
\end{lemma}

\begin{proof}
\emph{Conormal directions.} The conclusions are immediate for $r=n$ and for $r=0$, since in the
latter case all second derivatives vanish. Assume $0<r<n$, and set
$P=\nabla G$. Let $I$ be the ideal of polynomial relations among the
components of $P$, so that
\[
 k[y_1,\ldots,y_n]/I\simeq k[P_1,\ldots,P_n].
\]
Its fraction field has transcendence degree $r$ over $k$: in
characteristic zero the rank of the differentials $dP_i$ equals that
transcendence degree, and their matrix is $T$. The conormal sequence at
the generic point therefore has kernel of dimension $n-r$. Choose
$R_1,\ldots,R_{n-r}\in I$ whose gradients form a basis of this conormal
space. Equivalently, one may use generic smoothness of the integral
variety with coordinate ring $k[P]$. After extending scalars to $K$,
the vectors
\[
 w_j=(\nabla R_j)(P),\qquad 1\leq j\leq n-r,
\]
are independent. Differentiating $R_j(P)=0$ and using symmetry gives
$Tw_j=0$. Thus they form a basis of $N=\ker_K T$.

The conormal vectors need not a priori point in fixed directions. To
measure their variation we follow the polynomial flows they define.
The single-vector flow is the quasi-translation of
\cite[Proposition~1.3]{deBondt2018}; here each flow must preserve the
\emph{other} vectors as well. For each $j$, consider the derivation
\[
 D_j=\sum_{\ell=1}^n(w_j)_\ell\frac{\partial}{\partial x_\ell}.
\]
Since $D_jP=Tw_j=0$, the derivation kills every polynomial in the
components of $P$. In particular,
\begin{equation}\label{eq:mutual-invariance}
 D_jw_i=0\quad\text{for all }i,j,
 \qquad D_j^2x_\ell=0\quad\text{for all }j,\ell.
\end{equation}
The iterated Leibniz rule shows that $D_j$ is locally nilpotent. Its
exponential over $k[s]$ is consequently the substitution
$x\mapsto x+s w_j(x)$, and \eqref{eq:mutual-invariance} gives the
polynomial identities
\begin{equation}\label{eq:flow}
 P(x+s w_j(x))=P(x),\qquad
 w_i(x+s w_j(x))=w_i(x).
\end{equation}

\emph{On the quotient.} Fix $j$, let $W$ be the Jacobian matrix of $w_j$, and write
$T_s=T(x+s w_j(x))$. Differentiating \eqref{eq:flow} with respect to
$x$, and differentiating $w_j=(\nabla R_j)(P)$, respectively, yields
\begin{equation}\label{eq:flow-matrix}
 T_s(I+sW)=T,
 \qquad W=(H_{R_j})(P)T.
\end{equation}
The second identity implies $WN=0$. The relation $Tw_i=0$, evaluated
at the shifted point, and the second identity in \eqref{eq:flow} show
that $T_sw_i=0$ as well. Hence every $T_s$ annihilates the same subspace
$N$.

Here $T_s$ and $T$ descend as bilinear forms, not as endomorphisms:
a form killing $N$ gives a map $V\to V^*$ on $V=K^n/N$. By contrast,
$W$ descends as an endomorphism of $V$. With these interpretations,
the matrices in \eqref{eq:flow-matrix} act on the fixed
quotient. In a basis independent of $s$ they give
\begin{equation}\label{eq:quotient-flow}
 \overline T_s(I+sA)=\overline T,
\end{equation}
where $A$ is induced by $W$, $\overline T_s$ has entries in $K[s]$, and
$\det\overline T\ne0$. Taking determinants in
\eqref{eq:quotient-flow} gives a product of two polynomials equal to a
nonzero constant. In particular $\det(I+sA)$ is constant, and its value
at zero is one. Thus the characteristic polynomial of $A$ is a power
of its variable, so $A$ is nilpotent.

Moreover,
\[
 TW=T(H_{R_j})(P)T
\]
is symmetric. The operator $A$ is therefore selfadjoint for the
anisotropic form $\overline T$. If $A\ne0$, let $m\geq1$ be maximal
with $A^m\ne0$ and choose $v\in V$ with $A^mv\ne0$. Selfadjointness
would give
\[
 \overline T(A^mv,A^mv)
   =\overline T(v,A^{2m}v)=0,
\]
since $2m>m$. This contradicts anisotropy. It follows that $A=0$,
or $\operatorname{im}W\subseteq N$. As $j$ was arbitrary, every
partial derivative of every $w_j$ lies in $N$.

\emph{Descent.} The inclusion $\partial_\ell w_j\in N$ does not say that
the chosen basis vectors are constant. It says that their span is
constant: to see this, form the nonzero exterior product
\[
 \omega=w_1\wedge\cdots\wedge w_{n-r}
       \in\bigwedge^{n-r}K^n.
\]
Each partial derivative of $\omega$ belongs to the line $K\omega$,
because the derivative of each factor lies in $N$. Choose a nonzero
coordinate $\omega_J$ of this exterior product. For every coordinate
$\omega_L$ and every $\ell$,
\[
 \frac{\partial}{\partial x_\ell}
       \left(\frac{\omega_L}{\omega_J}\right)=0.
\]
A rational function in $k(x_1,\ldots,x_n)$ killed by all coordinate
derivations belongs to $k$; this follows successively from the
one-variable zero-derivative criterion in characteristic zero. The
normalized Pl\"ucker coordinates of $N$ thus lie in $k$. In the
Grassmannian chart determined by $J$, these coordinates give a basis
of $N$ with entries in $k$. This proves the asserted descent.

For $v\in N_0$, the identity $Tv=0$ says that
$\nabla(D_vG)=0$, so $D_vG\in k$. Choose linear coordinates whose last
$n-r$ coordinate directions form a basis of $N_0$. In these coordinates
$G$ is independent of the last $n-r$ variables after subtracting an
affine polynomial. A linear change preserves the absence of terms of
degree at most one, so in that case the constant directional derivatives
are zero.
\end{proof}

\section{Weighted initial forms}\label{sec:initial}

For $w=(w_1,\ldots,w_n)\in\mathbb Q_{>0}^n$ and
$\alpha\in\mathbb Z_{\geq0}^n$, set
$\operatorname{wt}_w(x^\alpha)=\sum_iw_i\alpha_i$. The largest weight
of a nonzero monomial of $\phi$ is $\deg_w\phi$, and
$\operatorname{in}_w\phi$ is the sum of the monomials of that weight.

We use the following standard form of Harder's theorem
\cite[\S9.1.2, Theorem~9.1.3]{Serre2007}: if $F$ is a field of
characteristic different from two and $H(s)$ is a symmetric matrix over
$F[s]$ with determinant in $F^\times$, then $H(s)$ is congruent over
$F[s]$ to a constant nondegenerate matrix. The invertible change of
basis is over the polynomial ring itself. In particular, on any
affine line $a+s(b-a)$ in the coefficient field, evaluation at its
two endpoints shows that $H_\phi(a)$ and $H_\phi(b)$ are isometric
whenever $\det H_\phi$ is a nonzero constant. Thus anisotropy at
one rational point is equivalent here to anisotropy at every rational
point. This observation alone does not imply that the matrices are
constant along the line.

\begin{lemma}\label{lem:initial}
Let $\phi\in k[x_1,\ldots,x_n]$ satisfy
$\det H_\phi\in k^\times$, and suppose that $Q=H_\phi(0)$ is
anisotropic over $k$. For every $w\in\mathbb Q_{>0}^n$, the matrix
$T=H_{\operatorname{in}_w\phi}$ over $K=k(x_1,\ldots,x_n)$ satisfies
\eqref{eq:quotient-anisotropy}.
\end{lemma}

\begin{proof}
The form $Q$ remains anisotropic over $K$. Indeed, after clearing
denominators a nonzero isotropic vector over $K$ would give a nonzero
polynomial vector $u(x)$ with $u(x)^{\mathsf T}Qu(x)=0$. Since $k$ is
infinite, there is $b\in k^n$ at which at least one nonzero component
of $u$ does not vanish. Then $u(b)$ is a nonzero isotropic vector over
$k$, a contradiction.

Multiplying all weights by a common positive integer does not change
the initial form. We may therefore assume for the moment that each
$w_i$ is a positive integer. Put $d=\deg_w\phi$, $G=\operatorname{in}_w\phi$,
and
\[
 H(s)=H_\phi(s^{w_1}x_1,\ldots,s^{w_n}x_n),
 \qquad E(s)=\operatorname{diag}(s^{w_1},\ldots,s^{w_n}).
\]
Here $H(s)$ has entries in $K[s]$, its determinant is a nonzero
constant, and $H(0)=Q$. In fact the anisotropic version of the
polynomial-ring theorem already suffices here
\cite[Theorem~13.4.3, p.~60]{Knebusch1970}. If a nonzero polynomial
vector were isotropic for $H(s)$, divide out the common power of $s$
in its entries and specialize at zero: the resulting nonzero vector
would be isotropic for $Q$ over $K$. Harder's theorem supplies
$C(s)\in\operatorname{GL}_n(K[s])$ and a constant symmetric matrix
$Q_0$ such that $H(s)=C(s)^{\mathsf T}Q_0C(s)$. Evaluation at zero
shows that $Q=C(0)^{\mathsf T}Q_0C(0)$. Consequently, with
$B(s)=C(0)^{-1}C(s)$,
\begin{equation}\label{eq:polynomial-isometry}
 H(s)=B(s)^{\mathsf T}QB(s).
\end{equation}

Only now do we multiply by the weights. Applying Harder's theorem
to $E(s)H(s)E(s)$ itself would not be valid: its determinant has a
factor $s^{2\sum_i w_i}$. Set $M(s)=E(s)H(s)E(s)$. By \eqref{eq:polynomial-isometry}, this is
the Gram matrix for $Q$ of the columns of $B(s)E(s)$. If
$p(s)\in K[s]^n$ is nonzero, anisotropy of its leading coefficient
implies
\begin{equation}\label{eq:norm-degree}
 \deg_s\bigl(p(s)^{\mathsf T}Qp(s)\bigr)
       =2\max_i\deg_sp_i(s).
\end{equation}
Bilinearity and \eqref{eq:norm-degree} therefore give, for nonzero
$v,u\in K^n$ with nonzero cross term,
\begin{equation}\label{eq:degree-cs}
 2\deg_s\bigl(v^{\mathsf T}M(s)u\bigr)
 \leq \deg_s\bigl(v^{\mathsf T}M(s)v\bigr)
     +\deg_s\bigl(u^{\mathsf T}M(s)u\bigr).
\end{equation}
The polynomial vectors $B(s)E(s)v$ and $B(s)E(s)u$ are nonzero,
because $B(s)E(s)$ is invertible over $K(s)$.

Every monomial of $\phi$ of weight $e$ contributes to $M_{ij}(s)$ a
term of degree $e$ in $s$: the factors $s^{w_i+w_j}$ exactly restore
the weights removed by the two derivatives. Hence
\begin{equation}\label{eq:top-coefficient}
 \deg_s M_{ij}\leq d,
 \qquad [s^d]M(s)=H_G=T.
\end{equation}
Suppose $v^{\mathsf T}Tv=0$. If $v=0$ there is nothing to prove;
otherwise \eqref{eq:top-coefficient} gives
$\deg_s(v^{\mathsf T}M(s)v)<d$. For any nonzero $u\in K^n$, its
corresponding diagonal degree is at most $d$. Inequality
\eqref{eq:degree-cs} then implies that a nonzero cross term has degree
strictly less than $d$; a zero cross term has the same required
coefficient vanishing. Thus $v^{\mathsf T}Tu=0$ for every $u$.
Symmetry gives $Tv=0$. Rescaling the weights back to their original
rational values leaves this conclusion unchanged.
\end{proof}

There is a quick parity check before the rank argument. With positive
integral weights, if the initial form is not affine, its Hessian
$T$ is nonzero. By polarization some $v\in K^n$ satisfies
$v^{\mathsf T}Tv\ne0$. Therefore $v^{\mathsf T}M(s)v$ has degree
exactly $d$ by \eqref{eq:top-coefficient}, and this degree is even
by \eqref{eq:norm-degree}. For ordinary weights this already
excludes every odd degree greater than one; the rank argument must
still rule out higher even degrees.

\section{Increasing the rank of the initial Hessian}\label{sec:proof}

We now prove Theorem~\ref{thm:main}. The freedom to change coordinates
within blocks of equal weights is important: it allows the kernel of
each initial Hessian to be removed without disturbing the weight
comparison.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Translate $a$ to zero and subtract the affine part of $\phi$.
These operations leave its Hessian hypotheses unchanged. Constant
invertible linear substitutions preserve them as well: the Hessian
changes by congruence, and its determinant is multiplied by a nonzero
constant square. If $n=1$, the nonzero constant second derivative
already gives $\deg\phi=2$. We may assume $n\geq2$.

Suppose for a contradiction that the ordinary degree is $D\geq3$.
Begin with all weights equal to one, so that the initial form $G$ is
the homogeneous part of degree $D$. Its Hessian has rank $r\geq1$,
since a polynomial of degree at least two in characteristic zero
cannot have zero Hessian. Lemmas~\ref{lem:kernel} and \ref{lem:initial}
show that the kernel of $H_G$ is constant and consists exactly of the
directions in which $G$ is independent.

More generally, suppose $G$ is weighted homogeneous of weight $D$
and has no ordinary affine terms. Its constant kernel splits into
the blocks of equal weights. To see this, write a constant kernel
vector as a sum of its components $v_b$ in the different blocks.
Each nonzero $D_{v_b}G$ is homogeneous of weight $D-b$. Since these
weights are distinct and $D_vG=0$, every $D_{v_b}G$ is zero.
Coordinate changes inside the separate blocks therefore isolate
$r$ \emph{active} variables on which $G$ depends. In these variables
the active $r\times r$ Hessian is nonsingular over $K$; the other
rows and columns are zero.

There are two distinct quantities in the induction. The boundary
weight $D$ never changes, whereas the number $r$ of directions visible
on its highest-weight face will increase. More precisely:
\begin{enumerate}
\item every monomial of $\phi$ has weight at most the fixed number $D$;
\item the initial form depends only on its active variables and has a
      nonsingular active Hessian;
\item all missing variables have one common weight, at least as large
      as every active weight;
\item at least one active variable has weight one.
\end{enumerate}
They hold at the starting stage after a linear change of variables.
The fourth condition follows from $r\geq1$.

Assume $r<n$. Some monomial of $\phi$ involves a missing variable,
for otherwise $H_\phi$ would have a zero row and column. None of those
monomials has weight $D$, since the current initial form is independent
of all missing variables. For a monomial $x^\alpha$ involving them,
let $m(\alpha)>0$ be the sum of its exponents in the missing variables
and let $e(\alpha)<D$ be its current weight. Increase the common
weight of the missing variables by
\begin{equation}\label{eq:first-tie}
 \delta=\min_{\substack{x^\alpha\text{ occurs in }\phi\\
                       m(\alpha)>0}}
               \frac{D-e(\alpha)}{m(\alpha)}.
\end{equation}
This is a positive rational number. Under the new weights every
monomial still has weight at most $D$, and at least one monomial
involving a missing variable has weight exactly $D$. Let $G'$ be the
new initial form. Setting the missing variables to zero gives
precisely the old $G$.

By Lemmas~\ref{lem:kernel} and \ref{lem:initial}, the kernel of $H_{G'}$
is constant and splits into weight blocks. The newly raised block has
weight strictly greater than all old active weights. No nonzero
constant vector supported on the old active variables belongs to this
kernel: set the missing variables to zero in the active components of
$H_{G'}v=0$ and use the nonsingular active Hessian of $G$. The splitting
therefore places the entire new kernel inside the newly raised block.
It is a proper subspace of that block. Indeed, if it were the whole
block, the absence of affine terms would make $G'$ independent of the
variables in that block, contrary to the monomial introduced at the tie.
Thus $\operatorname{rank}H_{G'}>r$.

A coordinate change within the raised block isolates the remaining
missing directions. The old active coordinates and their weights
stay fixed, while every newly active variable has the weight of this
block. All four induction conditions persist. After at most $n-r$
steps, the initial Hessian has full rank. Write $w_1,\ldots,w_n$ for
the resulting positive rational weights and again write
$G=\operatorname{in}_w\phi$.

Each nonzero term in $\det H_G$ has weight
\begin{equation}\label{eq:det-weight}
 nD-2\sum_{i=1}^n w_i.
\end{equation}
The Hessian entry $(H_\phi)_{ij}$ has weight at most $D-w_i-w_j$.
A determinant product that uses a term of smaller weight in any entry
therefore has weight strictly below \eqref{eq:det-weight}. Since
$\det H_G\ne0$, it is the nonzero leading part of $\det H_\phi$.
The latter is a nonzero constant, and so
\begin{equation}\label{eq:average-weight}
 \sum_{i=1}^n w_i=\frac{nD}{2}.
\end{equation}

At least one active variable has retained weight one, which is less
than $D/2$. Equation~\eqref{eq:average-weight} implies that some other
weight $w_j$ is greater than $D/2$. No monomial of $G$ can contain
$x_j^2$, since all weights are positive and $G$ has weight $D$.
Consequently $(H_G)_{jj}=0$. Lemma~\ref{lem:initial}, applied to the
coordinate vector $e_j$, now gives $H_Ge_j=0$. This contradicts the
full rank of $H_G$.

It follows that $\deg\phi\leq2$. Its nonzero Hessian determinant
excludes degree at most one, proving $\deg\phi=2$.
\end{proof}

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical
research investigations directed by the author. OpenAI's GPT-6 Pro was
used in earlier manuscript preparation, and GPT-6.2 Astra was used in
further literature review and revision.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}